\documentclass[11pt,letterpaper]{article}

\usepackage{authblk}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=1.02in,right=1.02in,top=1in,bottom=.96in,
            headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{076869}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
            bookmarksnumbered=true,pdfdisplaydoctitle=true,
            pdftitle={},
            pdfsubject={}]{hyperref}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{12pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\NN}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\legal}{\mathrel{\simeq}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv\hspace{.25em}#1}}}
\newcommand{\paperdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{On Cop Number and Hole Spectra}

\author[1]{Alexander Clow\,\thanks{Supported by the Natural Sciences and Engineering Research Council of Canada (NSERC) through PGS D-601066-2025. Author contact: {alexander\_clow@sfu.ca}}}
\date{}

\begin{document}
\thispagestyle{plain}

\maketitle

\begin{abstract}
\noindent
A hole in a graph $G$ is an induced cycle of length at least $4$.
Given a graph $G$ we let the hole spectrum of $G$, written $\HH(G)$
be the set of all lengths of holes appearing in $G$.
Generalizing earlier work by Sivaraman on graphs with no long hole
we show that every graph $G$ has cop number 
at most $|\HH(G)|+1$.
Furthermore, generalizing work by Clow and Zaguia we prove that there exists 
$P_k$-free graphs with cop number $(1-o(1))k$.
We then spend some time considering the cop number of graphs where $\HH(G)$
is a sparse set, and settings where $G$ is bipartite with no long hole.
This manuscript is an LLM produced write up of results obtained by the author 
using LLM assistance.
The proofs and statements included were not one shotted, and a non trivial contribution was made by the author.
The manuscript exists to establish precedence for these results
and permit the author adequate time to prepare a proper write up of this work.
Many of the proofs included are not in their final form, and are insufficiently presented here.
\end{abstract}

\section{Statement from the Human Author}

All contents of this write up, with the exception of this statement and the abstract,
were written by an LLM.
This manuscript is not how I would like to be sharing these results for the first time,
and I am aware sharing them this way is not ideal, as the current presentation
of the proofs is, to be blunt, dramatically inadequate.
At time of writing this I have already begun the process of digesting 
these proofs and writing them properly.
So I can say with confidence that much better versions of these proofs exist.
I am excited to share the properly written versions of these arguments, as I think some of them are really nice.
In particular, I have already found a much cleaner way to write a proof of 
Theorem~\ref{thm:upper}, which is reminiscent of Sivaraman's work in \cite{Siv}
as well as the non-monotone (with respect to the cop territory) applications of the Gy\'{a}rf\'{a}s path arguments used by myself and Meger in \cite{CM}.

Now, given this I feel it important to explain two things with the rest of this statement.
First, if I do not believe this to be a proper write up why am I sharing it?
Second, what elements of this write up constitute my work, and what is AI?
I will try to answer these in order, but some going back and forth is useful.

I am sharing this manuscript in its current form 
because I am worried about being scooped by a version of this paper that will be poorly written.
You might say, then why are you submitting a poorly written version?
My answer is that this version will not be submitted for publication, 
and it will be clearly marked (per this statement and tags),
as a manuscript that will be replaced by a more complete version later.
This more complete version will then be shared in the normal manner.

I enjoy working in a mathematical community where results can be shared, ideas communicated, and 
questions posed without risking being scooped. 
I do not want to begin hiding everything I am doing because of the current situation (as of December 2026).
Nor do I want to be in a constant race to write up results while looking over my shoulder.
I think this sort of hiding and rushing 
decreases the quality of the work and I think it is 
fundamentally anti-scientific.
Moreover, it would remove many of the best parts of mathematics that has made me fall
in love with this profession.
As a result, I have spoken about some aspects of this work publicly already,
and I wish to continue doing so while I prepare a proper submission.
This manuscript exists to allow me the space to share these ideas and not compromise the quality of my writing in exchange for speed.

All of these reasons are compounded by the fact I am a PhD student
and that some content in this work is intended for my PhD thesis.
I care about this topic and I want to do it justice instead of rushing out bad writing.
Also, because of this being related by my thesis topic
the risk posed by being scooped on this material is substantially higher than if it were a
normal piece of research.

Now, moving onto the complicated issue of what is my work in this manuscript and what is not.
The content of this manuscript constitutes approximately 2 months of work done, heavily using several versions of GPT Astra 
(from Mid October to the day of submission).
Like many mathematicians I have quite mixed feelings about using LLMs.
This project constitutes the first substantial work I will be releasing that resulted from LLM work.
I decided to conduct this research using an LLM primarily because 
it seems they are becoming extremely relevant (to put it mildly).
Many of the top open problems in my area, which I have really enjoyed keeping up with,
are being knocked down.
As a PhD student who will be applying for postdocs in the next 1 to 2 years 
I feel I need to have some level of experience doing this sort of work in order to be competitive
for jobs.
As someone with an established track record of researching without LLMs, I deliberately took on this project 
with the intention of gaining experience working with these tools.

As the two month timeline suggests, these results were not obtained instantly.
The current version of Theorem~\ref{thm:upper}
appeared quickly in the project, first appearing on October 23rd.
Although, as the reader will discover the proof as written by the LLM
is quite badly presented compared to similar arguments in the literature.
All other results were not as easily generated without first building up substantial context in the chat.

A significant portion of this context 
was me providing the LLM with high level descriptions of my own proofs, 
as well as my interpretations of other proofs from the literature, and ideas for how these ideas could be pushed further.
My other major contribution was to propose what the natural questions were to study here, and
prune approaches the LLM wanted to attempt that seemed unlikely to produce a result.
For example, the first progress on constructing
$P_k$-free graphs with cop number great than $(\frac{1}{2}-o(1))k$
came from me explaining in plain language the reason for why the random graph 
argument I used with Zaguia in \cite{CZ} works, and what the barriers to having it generalized were.
Prior to this, the LLM had been attempting for approximately a month (not continuously) to solve this problem or 
determine the cop number of $P_k$-free graphs was at most $(\frac{1}{2}+o(1))k$.
As the reader can verify, the proof of Theorem~\ref{thm:lower} is exactly a generalization of the 
proof I used with 
Zaguia in \cite{CZ}
to show that there exists graphs with cop number equal to independence number equal to $k$ for all $k$.
Similarly, work done on sparse hole spectrum and consecutive forbidden lengths are motivated 
by my non LLM assisted (other than editing and checking if open problems were non-trivial) 
work on graphs with no long or short holes \cite{Clow}.
In all of these cases the proofs or constructions used are generalizations of those used in the literature,
in particular in my earlier work
(or in the case of Section~4 most examples are derived from projective planes which are well studied).

 As a result, I feel I made a non-trivial contribution.
 I also think I am especially well placed to rewrite these proofs and put them in the proper context 
 of the wider literature.
 I hope to do so in a shareable format soon .

\section{Counting hole lengths}\label{sec:delays}
Graphs in the game are finite, nonempty, connected, simple and undirected.
The cops choose their initial vertices, the visible robber chooses a vertex,
and the cops move first. Each piece may stay or traverse an edge on its
side's turn. Cops may share vertices. Capture occurs as soon as a cop and
the robber coincide. Write \(c(G)\) for the least winning number of cops
and \(x\legal y\) for equality or adjacency.

A \emph{hole} is an induced cycle of length at least four. Write
\(\HH(G)\) for the set of its possible lengths in \(G\).
The path \(P_k\) has \(k\) vertices, and \(P_k\)-free means that there
is no induced copy of \(P_k\). We use \(N[X]\) for the closed neighborhood
of a vertex set \(X\), abbreviating \(N[\{v\}]\) to \(N[v]\).
All logarithms are natural unless a base is indicated.

\begin{theorem}\label{thm:upper}
For every graph \(G\) in the game, \(c(G)\le |\HH(G)|+1\).
\end{theorem}

\subsection*{Earlier bounds and the spectrum}
\step{A bound in terms of the largest length}
For \(h\ge3\), a graph with no hole longer than \(h\) is called
\(h\)-chordal. Joret, Kami\'nski and Theis~\cite[Proposition~3]{JKT} and
Kosowski, Li, Nisse and Suchan~\cite[Theorem~1]{KLNS} give \(h-1\) cops. Sivaraman~\cite[Theorem~0.1]{Siv} gives
\(h-2\) by growing an induced path. If \(d\) lengths in \([4,h]\)
are missing, Theorem~\ref{thm:upper} gives \(h-2-d\).

\step{Holes forced by a large cop number}
For \(k\ge5\), Liu~\cite[Corollary~1]{Liu} gives \(k-3\) cops on
\(P_k\)-free graphs missing any one cycle length in \([4,k]\).
Masjoody~\cite[Proposition~2.1(4)--(5)]{Mas} proves a local statement.
In a connected \(P_k\)-free graph with cop number \(k-2\), every vertex
lies on an induced \(k\)-cycle and some vertex lies on holes of all
lengths \(4,\ldots,k\). A recent online note~\cite{AFTD} reports the
all-lengths conclusion for every vertex when \(k\ge6\).
Clow and Zaguia~\cite[Theorem~1.2]{CZ} obtain all hole lengths from
\(4\) to \(a+1\) under the different hypothesis that both cop number
and clique cover number equal \(a\ge3\).
Our bound counts distinct lengths without requiring a common vertex.

\step{A related treewidth theorem}
Chudnovsky and Maier~\cite[Theorem~1.3]{ChM} count all induced cycle
lengths, including three when there is a triangle. For fixed \(t\), this count controls treewidth on \((K_{t+1},K_{t,t})\)-free graphs.
Combined with~\cite[Proposition~5]{JKT}, this gives a qualitative cop bound
on that subclass. Theorem~\ref{thm:upper} applies with no clique or
biclique restriction. Together these results give an instance of
Clow's hereditary-class conjecture~\cite[Conjecture~4.2]{Clow}, taking
the class of graphs with at most a fixed number of hole lengths.

\step{The walk lemma} The key is to convert a repeated vertex or a chord of a walk into a move
that shortens the pursuit. The cops inspect just one recorded destination
per turn.

\begin{lemma}\label{lem:walk}
Let \(n=|V(G)|\ge2\). Every walk \(w_0,\ldots,w_n\), with stays allowed,
has indices \(a<b\) with \(w_a\legal w_b\) and either \(b-a=2\) or
\(b-a+1\in\HH(G)\) with \(b-a\ge3\).
\end{lemma}
\begin{proof}
Some vertex repeats. If two successive positions agree, extend the pair
one step on either available side to obtain separation two. Otherwise
choose \(w_a\legal w_b\) of minimum separation \(g=b-a\ge2\).
If \(g>2\), then \(w_a=w_b\) would give \(w_{a+1}\legal w_b\) at
separation \(g-1\). Hence the endpoints are distinct. Minimality rules out
every other repetition and every chord on this segment. Closing it by
\(w_bw_a\) gives a hole of length \(g+1\).
\end{proof}

\subsection*{Pursuit with prescribed delays}
Joret, Kami\'nski and Theis~\cite[Proposition~2]{JKT} send a leader along a shortest
path to the robber's starting point and then along the robber's walk.
Their Proposition~4 spaces followers two steps apart for bipartite graphs.
Here the spacings depend on the spectrum. After a shortcut we must
reassign the followers and restore their delays. For a different pursuit
along an induced path, see the train-chasing lemma of Masjoody and
Stacho~\cite[Lemma~7 of the preprint]{MS}.
\begin{proof}[Proof of Theorem~\ref{thm:upper}]
The case \(n=1\) is immediate. Order the lengths as \(s_1<\cdots<s_k\)
and assign the \(k+1\) cops the lags
\[
  \lambda_0=0,\qquad \lambda_j=s_j-3\quad(1\le j\le k),
  \qquad L=\lambda_k .
\]
A formation just before a cop turn consists of a recorded walk
\(p_0,\ldots,p_{T+D}\), where \(T\ge L\), cop \(j\) is at
\(p_{T-\lambda_j}\), and the robber is at \(p_{T+D}\).
The last \(D\) steps form a queue from the leader to the robber.
In an ordinary round all cops advance one step along the walk and the
robber's reply is appended. Thus \(T\) increases by one and \(D\) is unchanged.

Start together at a vertex and take a shortest path to the robber as the
initial queue. If \(D\le1\), capture is immediate or on the first turn.
Otherwise the leader follows the queue, appending each reply, and cop \(j\)
waits \(\lambda_j\) rounds before copying the leader. After \(L\) rounds
the formation holds unless capture has occurred.

\step{Finding a shortcut}
At every formed turn inspect \(p_{T+2}\). If any cop can reach it in one
move, use that move. Otherwise play an ordinary round. Suppose the search
starts at \(T_0\). If it lasts to \(T_0+n-2\), the record then extends to
\(p_{T_0+n}\), since \(D\ge2\). Apply Lemma~\ref{lem:walk} to the segment
starting at \(T_0\) of \(n+1\) positions. In global indices it gives
\(a<b\) with \(p_a\legal p_b\) and \(b-a-2=\lambda_i\) for some \(i\).
At the turn \(T_*=b-2\), which lies in the search interval,
\[
             p_{T_*-\lambda_i}=p_a,\qquad p_{T_*+2}=p_b .
\]
So that inspection succeeds unless an earlier one already did.
The later endpoint \(b\) determines the turn of the successful test.
At that turn \(p_b\) was already known. This proves the bound of \(n-1\)
inspections without requiring advance knowledge of the robber's walk.

\step{Shortening the queue}
On a successful turn \(T\), cop \(i\) goes from \(A=p_{T-\lambda_i}\)
to \(B=p_{T+2}\) and takes the lead. This is a stay if \(A=B\). If \(D=2\), this captures.
Otherwise the remaining \(D-2\) old steps followed by the robber's reply
give a queue of length \(D-1\). The new leader keeps following this queue.

\step{Restoring every lag}
Call the end of that round time \(0\). All followers start their routes
\emph{on the shortcut turn}, so arrival time equals route length minus one.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}llll@{}}
\toprule
Old cop & Route to \(B\) & Arrival time & New lag \\
\midrule
\(0\le j<i\) & Follow the old walk to \(B\) & \(\lambda_j+1\) & \(\lambda_{j+1}\) \\
\(i<j\le k\) & Follow it to \(A\), then take \(AB\) & \(\lambda_j-\lambda_i\) & \(\lambda_j\)\\
\bottomrule
\end{tabular}
\end{center}
The lags are strictly increasing integers. Each cop arrives by its new lag
\(\mu\), waits at \(B\) through time \(\mu\), then copies the new leader
with delay \(\mu\). In particular, when \(i>0\) the old leader \(j=0\)
arrives at time \(1\) and fills lag \(\lambda_1\). When \(i=0\) all
followers keep their lags. Every lag is filled exactly once. At time \(L\)
the leader's route from \(B\), including the queue, is the new record,
with \(T=L\) and \(D\) decreased by one. Repetition forces capture.
\end{proof}

\subsection*{Consequences of the pursuit strategy}
If the initial distance is \(D_0\ge2\), there are at most \(D_0-1\)
searches, one initial formation and at most \(D_0-2\) reassemblies.
Counting the capture turn, the strategy takes at most
\[
                        (D_0-1)(n-1+L)
\]
cop turns. It also works for \(k=0\), with a single leader and \(L=0\).

\begin{corollary}\label{cor:path}
If every hole has length at most \(h\), where \(h\ge3\), then
\(c(G)\le h-2\). In particular, a \(P_k\)-free graph has \(c(G)\le k-2\)
for \(k\ge3\).
\end{corollary}
\begin{proof}
There are at most \(h-3\) lengths from \(4\) to \(h\). Also, any hole
of length at least \(k+1\) contains an induced \(P_k\) on \(k\) consecutive
vertices. Apply Theorem~\ref{thm:upper} in each case.
\end{proof}
These are the bounds of Sivaraman~\cite[Theorem~0.1]{Siv} and of
Joret, Kami\'nski and Theis~\cite[Proposition~2]{JKT}, respectively.
On \(P_k\)-free graphs, the induced-path strategies
in~\cite{MS,SivPath} also bound capture time directly in terms of \(k\).
Sivaraman~\cite[Conjecture~0.1]{SivPath} asks whether \(k-3\) cops suffice
for \(k\ge5\). Chudnovsky, Norin, Seymour and Turcotte~\cite{CNST}
proved the \(k=5\) case. For additional forbidden trees, see
Liu~\cite{Liu}, Clow and Meger~\cite{CM}, and Gupta, Pradhan and Swain~\cite{GPS}.

\section{The random construction}\label{sec:random}
\begin{theorem}\label{thm:lower}
For every integer \(k\ge\lceil e^{256}\rceil\), there is a connected
\(P_k\)-free graph \(G\) such that
\[
  \HH(G)=\{4,5,\ldots,k\},\qquad
  c(G)\ \ge\
  \left\lceil k\left(1-\frac{9}{2}\,\frac{\log\log k}{\log k}\right)\right\rceil .
\]
The same construction gives the asymptotic lower bound
\(k\bigl(1-(2+o(1))\log\log k/\log k\bigr)\).
\end{theorem}

Clow and Zaguia~\cite[Theorem~1.1]{CZ} obtain \(c(G)=a\) with a cover by
\(a\) cliques. Each clique contributes at most two vertices to an induced
path, so \(a=\lfloor(k-1)/2\rfloor\) gives a \(P_k\)-free example.
Theorem~\ref{thm:lower} exceeds this threshold for all sufficiently large \(k\).

The construction starts with an intersection graph in which a small cop
placement leaves many vertices undominated. We take copies of this graph
and add random edges between copies. These edges give the robber many
escape routes. To limit induced paths after adding the edges we bound
the order of an \emph{induced linear forest}, an induced subgraph whose
components are paths, including single vertices. The part of any induced
path in one copy is such a forest, even if the path revisits the copy.

\begin{lemma}[Completing the spectrum]\label{lem:wheel}
Suppose \(k\ge5\) and every induced path of a connected graph \(F\)
has at most \(k-2\) vertices. There is a \(P_k\)-free graph \(G\) with
\(\HH(G)=\{4,\ldots,k\}\) and \(c(G)\ge c(F)\).
\end{lemma}
\begin{proof}
Fix \(z\in V(F)\). For each missing length add a disjoint cycle of that
length and join every vertex of the cycle to \(z\). These are all the
new edges. A cycle meeting a new rim and the rest of the graph must lie
in the wheel at \(z\). A cycle of length at least four in that wheel
through \(z\) has a chord. Thus each wheel contributes exactly its rim
length, and \(F\) contributes no length above \(k\).

An induced path within a rim has at most \(k-1\) vertices. A path using
\(z\) and a rim can take only immediate neighbors of \(z\) from the rims.
With two such neighbors the path has order three. With one it has order at
most \(1+(k-2)\). Finally, use the retract argument of Berarducci and
Intrigila~\cite{BI}. Projecting every rim vertex to \(z\) and fixing
\(F\) takes legal moves to legal moves. A robber staying in \(F\) can
therefore evade the projected cops whenever fewer than \(c(F)\) are used.
\end{proof}

\subsection{Escape between copies}
Clow and Zaguia~\cite[Section~2, especially Lemma~2.4]{CZ} add random
edges between cliques and let the robber escape into a clique without a cop.
We replace the cliques by copies of \(B\) and allow up to \(t\) cops in the
destination. A vertex is \emph{safe} if it lies outside all closed cop
neighborhoods. For the related existential-closure criterion, see
Pra{\l}at~\cite[Section~3]{Pr}.

\begin{lemma}\label{lem:copies}
Let \(m,v\ge2\) and \(0\le t<v\) be integers. Let \(B\) be a graph on
\(N\) vertices with \(mN\le v^3\). Suppose every placement of at most
\(t\) cops in \(B\) leaves at least
\[
                            D=16m^2v^2\log v
\]
safe vertices. If every induced linear forest of \(B\) has order at most
\(d\), there is a connected graph \(F\) in which every induced linear
forest has order at most \(md\) and
\[
                         c(F)\ge(m-1)(t+1).
\]
\end{lemma}
\begin{proof}
Take \(m\) disjoint copies of \(B\). Independently add each possible
edge between different copies with probability
\(\rho=1/(2m(t+1))\). The bound on induced linear forests holds in
every outcome, by restriction to each copy.

Put \(K=(m-1)(t+1)-1\). We seek the following property simultaneously
for every placement of \(K\) cops, every unoccupied vertex \(z\), and
every copy \(B'\) different from the one containing \(z\) that has at most
\(t\) cops. We require that
\begin{quote}
\itshape
some neighbor of \(z\) in \(B'\) is safe for the entire placement.
\end{quote}
For a fixed choice of these data, at least \(D\) vertices \(w\) of \(B'\)
are safe from its internal cops. For one such vertex, require the edge
\(zw\) and forbid the edges from \(w\) to all distinct external cop
positions. Since \(z\) is unoccupied these requirements are compatible,
and their joint probability is at least
\[
          \rho(1-\rho)^K\ \ge\ \rho(1-K\rho)
              \ \ge\ \frac{1}{4m(t+1)} .
\]
Distinct candidates use disjoint sets of random edges. There are at most
\(m(mN)^{K+1}\) choices of the data, including repetitions of cop
positions. By the union bound the probability of any failure is at most
\[
 \begin{aligned}
 m(mN)^{K+1}\exp\!\left(-\frac{D}{4m(t+1)}\right)
   &\le m\exp\!\bigl(3mv\log v-4mv\log v\bigr)\\
   &=m\exp(-mv\log v)<1 .
 \end{aligned}
\]
Here \(t+1\le v\) and \(K+1\le mv\). Fix an outcome with the property.

At least two copies have at most \(t\) cops, since \(m-1\) copies with
\(t+1\) cops each would exceed the budget. Thus every unoccupied \(z\)
has a safe neighbor. In particular every vertex has degree greater than
\(K\). Otherwise one could occupy all its neighbors and place any spare
cops elsewhere, leaving the vertex unoccupied.

Take any connected component \(F\). It has more than \(K\) vertices.
After the initial placement in \(F\), select an unoccupied \(z\) and
start the robber at a safe neighbor of \(z\). After each cop turn the
robber is still unoccupied and can again move to a safe neighbor.
All these neighbors belong to \(F\). This wins against \(K\) cops.
\end{proof}

\subsection{A family of sets with small pairwise intersections}
For the proof of Theorem~\ref{thm:lower} let \(k\ge\lceil e^{256}\rceil\) and set
\begin{equation}\label{eq:parameters}
\begin{gathered}
 x=\log k,\qquad y=\log x,\qquad
 r=\left\lfloor\frac{x-20y}{\log(2x)}\right\rfloor,\qquad m=r^2,\\
 d=\left\lfloor\frac{k-2}{m}\right\rfloor,\qquad v=(r-2)d+2,\qquad
 M=\left\lfloor v^3/x^8\right\rfloor .
\end{gathered}
\end{equation}
We record the estimates used below. Since \(x\ge256\), we have
\(y/x\le1/46\), \(\log 2\le y/8\), and \(e^x\ge 80x^4\). Each inequality
holds at \(256\) and persists by monotonicity. Consequently
\[
 \frac{12x}{25y}\le \frac{8(x-20y)}{9y}-1\le r\le x,\qquad
 2x^3\le\frac{k}{3r}\le v\le k,\qquad
 \frac{v^3}{2x^8}\le M\le\frac{v^3}{x^8}.
\]
Indeed \(r\ge 22\), and rounding \(d\) down gives
\(v\ge(k-2)/(2r)-r+2\ge k/(3r)\), while \(v\le k/r+2\).

The sets below form a partial Steiner \((v,r,3)\)-system, since each
triple belongs to at most one block. For independence numbers at fixed
parameters see R\"odl and \v{S}inajov\'a~\cite{RS} and Eustis and
Verstra\"ete~\cite{EV}. Here \(r\) grows, and every large \(W\) must
contain many blocks, so we give the estimates explicitly.

\begin{lemma}\label{lem:packing}
There is a family \(\mathcal A\) of at most \(M\) distinct \(r\)-subsets
of a \(v\)-element set such that any two intersect in at most two points
and every \(W\) of size at least \(v/x\) contains at least
\(D=16m^2v^2\log v\) members of \(\mathcal A\).
\end{lemma}
\begin{proof}
Sample \(M\) independent uniform \(r\)-sets with replacement. Fix an
eligible \(W\). Write \(f\) for the probability that a sample lies in \(W\),
and \(\mu=Mf\) for the expected number of such samples. Since \(v\ge2xr\),
\[
 f=\prod_{i=0}^{r-1}\frac{|W|-i}{v-i}
     \ge(2x)^{-r}\ge x^{20}/k,\qquad
 \mu\ge \frac{v^3 x^{12}}{2k}\ge\frac{v^2 x^{11}}{6}.
\]
The binomial lower tail~\cite[Section~2.1]{JLR} gives probability at most \(e^{-\mu/8}\) of
fewer than \(\mu/2\) samples in \(W\). Indeed, for their count \(X\),
\(\E[2^{-X}]=(1-f/2)^M\le e^{-\mu/2}\), so Markov's inequality suffices.

Join two sample indices if their sets share at least three points.
Conditionally on any value of the first set, the conflict probability
\(\pi\) is at most \(\binom r3(r/v)^3\le r^6/(6v^3)\), by a union bound
over triples. In particular \(M\pi\le1/(6x^2)\).
Delete the endpoints of a maximal matching in this conflict graph.
No conflict survives, including any pair of equal samples.

If at least \(\mu/4\) samples in \(W\) are deleted, the matching contains
\(\ell=\lceil\mu/8\rceil\) disjoint pairs, each orientable with its first
sample in \(W\). There are at most \(M^{2\ell}/\ell!\) such collections
of oriented pairs. For a fixed collection the events on its pairs are
independent, each of probability at most \(f\pi\). Thus the probability
of this loss is at most
\[
 \frac{M^{2\ell}}{\ell!}(f\pi)^\ell
 \le \left(\frac{eM^2 f\pi}{\ell}\right)^\ell
 \le (8eM\pi)^\ell\le e^{-\mu/8}.
\]
Both failure events over all \(W\) have total probability at most
\(2^{v+1}e^{-v^2x^{11}/48}<1\). In a successful outcome each \(W\)
retains at least \(\mu/4\ge v^2x^{11}/24\ge D\) samples, since
\(m^2\log v\le x^5\) and \(x^6\ge384\).
\end{proof}

\subsection{From the set family to a large cop number}
\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Use the parameters in \eqref{eq:parameters} and the family \(\mathcal A\)
of Lemma~\ref{lem:packing}. Let \(B\) be its intersection graph. Distinct
members are adjacent exactly when they intersect. Put
\[
                 t=\left\lfloor (1-1/x)\frac{v}{r}\right\rfloor .
\]
Any \(t\) members cover at most \(tr\le(1-1/x)v\) points. Their complement
contains at least \(D\) members by Lemma~\ref{lem:packing}, so a placement
of at most \(t\) cops leaves at least \(D\) safe vertices in \(B\).

A nonempty induced linear forest on \(s\) vertices with \(a\) components
has \(s-a\) edges. No point belongs to three of its sets, as they would
form a triangle. Thus the union of its sets has size at least
\[
                        rs-2(s-a)=(r-2)s+2a .
\]
The union has size at most \(v=(r-2)d+2\), so \(s\le d\).
Also \(m|V(B)|\le mM\le v^3\). Lemma~\ref{lem:copies} gives a connected
\(F\) with all induced paths of order at most \(md\le k-2\).
Apply Lemma~\ref{lem:wheel} to get \(G\) with the required spectrum and
path bound. Keeping the integer parameters gives
\begin{equation}\label{eq:sharp}
 c(G)\ge(m-1)\left(\left\lfloor(1-1/x)\frac{v}{r}\right\rfloor+1\right).
\end{equation}
In particular, since \(md\ge k-m-1\),
\[
 \begin{aligned}
 c(G)&\ge (1-1/m)(1-1/x)(1-2/r)\,md\\
     &\ge k\left(1-\frac{1}{m}-\frac1x-\frac2r-\frac{m+1}{k}\right).
 \end{aligned}
\]
In units of \(y/x\) the four losses are bounded, in order, by
\(1/10,\ 1/5,\ 25/6,\ 1/40\). Indeed \(1/m\le(25y/(12x))^2\),
\(y>5\), \(r\ge12x/(25y)\), and \(k\ge80x^4\).
Their sum is less than \(9/2\), which proves the explicit bound by
integrality. Since \(r\sim x/y\), only \(2/r\) contributes to the
first-order loss on this scale.
\end{proof}

\begin{corollary}\label{cor:both}
Define \(p(k)\) as the largest cop number of a connected \(P_k\)-free
graph and \(f(k)\) as the largest cop number with exactly \(k\) hole
lengths. Then
\[
                p(k)\le k-2\quad(k\ge3),\qquad f(k)\le k+1,
          \qquad \lim_{k\to\infty}\frac{p(k)}k
                 =\lim_{k\to\infty}\frac{f(k)}k=1 .
\]
The second limit already holds with the spectrum fixed to
\(\{4,\ldots,k+3\}\).
\end{corollary}
\begin{proof}
The upper bounds are Corollary~\ref{cor:path} and Theorem~\ref{thm:upper}.
Apply Theorem~\ref{thm:lower} first with path order \(k\) and then with
path order \(k+3\). The latter graph has exactly \(k\) lengths.
\end{proof}

Even before the rims are added, \(F\) has at least \(c(F)-1=(1-o(1))k\)
distinct hole lengths by Theorem~\ref{thm:upper}. The rims only complete
the small set of missing lengths.

\step{Implications for two questions}
Clow and Meger~\cite[Problem~6.3]{CM} ask for a \(P_k\)-free graph
with \(c(G)>\lfloor(k-1)/2\rfloor\) for each \(k\ge6\).
Theorem~\ref{thm:lower} gives such graphs for \(k\ge\lceil e^{256}\rceil\).

Clow~\cite[Conjecture~4.4]{Clow} proposes \(c(G)\le K/2+C\) for an
absolute constant \(C\) whenever all holes have length below \(K\).
In Theorem~\ref{thm:lower}, take \(K=k+1\). Then \(c(G)/K\to1\), so
\(c(G)-K/2\to\infty\). This disproves Clow's conjecture and is compatible
with Sivaraman's \(k-3\) conjecture~\cite{SivPath}.

\subsection{Smaller examples for a fixed error}
\begin{proposition}\label{prop:small}
For every fixed \(\varepsilon>0\) and all sufficiently large \(k\), the
graph in the qualitative conclusion of Theorem~\ref{thm:lower} can be
chosen with \(O_\varepsilon(k^2\log k)\) vertices and
\(c(G)\ge(1-\varepsilon)k\).
\end{proposition}
\begin{proof}
Fix \(r\ge3\) large enough that
\((1-1/r^2)(1-1/r)(1-2/r)>1-\varepsilon\).
Keep \(m=r^2,\ d=\lfloor(k-2)/m\rfloor,\ v=(r-2)d+2\), and use
\(t=\lfloor(1-1/r)v/r\rfloor\) and \(D=16m^2v^2\log v\).
Sample
\[
                    M=\left\lceil 64m^2(2r)^r v^2\log v\right\rceil
\]
independent uniform \(r\)-sets. For large \(v\), each \(W\) of size at
least \(v/r\) contains a given sample with probability at least
\((2r)^{-r}\). The binomial estimate from Lemma~\ref{lem:packing} and
a union bound show that with probability tending to one every such \(W\)
contains at least \(2D\) samples. The expected number of conflicting
pairs is at most \(\binom M2 r^6/(6v^3)=O_r(v\log^2 v)=o(D)\).
By Markov's inequality we can simultaneously have at most \(D/2\)
conflicts. Delete both endpoints of every conflict. At least \(D\) samples
remain in each \(W\).

Now \(mM\le v^3\) for large \(v\). The proof of
Theorem~\ref{thm:lower} applies with \(1/r\) in place of \(1/x\) in the
definition of \(t\), giving the desired bound since \(md/k\to1\).
There are at most \(mM\) vertices before the rims and at most
\(\sum_{i=4}^k i\) additional vertices.
\end{proof}

\section{Widely separated lengths}\label{sec:sparse}
We now require all spectra to lie in a \emph{single} infinite set
\(S=\{s_1<s_2<\cdots\}\) with \(s_{i+1}-s_i\to\infty\). This implies
\(|S\cap[1,X]|/X\to0\), since eventually each gap exceeds any prescribed
constant. In particular a growing interval of consecutive short lengths
cannot occur. We will keep \(4,5,6\) in the main construction.

There is an instructive comparison with coloring. Scott and
Seymour~\cite{SS} prove that triangle-free graphs of sufficiently large
chromatic number have holes of any prescribed number of consecutive
lengths. For a fixed \(S\) with diverging gaps this bounds the chromatic
number in the triangle-free case. The constructions below give unbounded
cop number even with a bipartition.

The weaker test \(|\HH(G)|/\max\HH(G)\to0\) permits a simple example
with \(c(G)\sim k\). Take the graph from Corollary~\ref{cor:both} with
\(k-1\) consecutive lengths and add a cycle of length \(k^3\) along
an edge, as in Lemma~\ref{lem:edge} below. The new spectrum has \(k\)
lengths and ratio \(1/k^2\), but the union over \(k\) contains every
integer from four onward.

Write \(S_L(H)\) for the graph obtained by replacing each edge of \(H\)
by a path of \(L\) edges with its own internal vertices. Let \(\CC(H)\)
be the set of lengths of all simple cycles of \(H\), including triangles
and cycles with chords. For \(L\ge2\),
\begin{equation}\label{eq:subdivide}
                 \HH(S_L(H))=\{L\ell:\ell\in\CC(H)\}.
\end{equation}
Indeed a cycle traverses whole replacement paths because internal
vertices have degree two. Contracting these paths gives a simple cycle
in \(H\). Conversely the expansion of any simple cycle is induced.
Each internal vertex already uses both its incident edges and no two
original vertices are adjacent. This explains why controlling the ordinary
cycle lengths of \(H\) is useful here.

Berarducci and Intrigila~\cite{BI} proved monotonicity of the cop
number when every edge receives the same even number of new vertices.
Joret, Kami\'nski and Theis~\cite[Corollary~10 and Proposition~11]{JKT}
treat every uniform subdivision and bound the increase by one. Their
parameter counts inserted vertices, so it equals \(L-1\) here.

\subsection{An exact game on a subdivided incidence graph}
For a prime power \(q\), let \(I_q\) be the incidence graph of
\(\mathrm{PG}(2,q)\). Its points and lines are the one- and two-dimensional
subspaces of \(\mathbb F_q^3\), adjacent by inclusion. There are
\(n_q=q^2+q+1\) objects of each kind, by counting nonzero vectors up to
scalar and using duality. Each line has \(q+1\) points and each point
lies on \(q+1\) lines. Two points span a unique line and two lines meet
in a unique point. Thus \(I_q\) is bipartite with no four-cycle.

The case \(L=1\) is due to Pra{\l}at~\cite[Theorem~4.1]{Pr}.
See also Bonato and Burgess~\cite[Corollary~4.2]{Burgess} for the design
setting. The lower bound then follows from the girth bound of Aigner
and Fromme~\cite{AF}. We give strategies valid for all \(L\).

\begin{proposition}\label{prop:plane}
For every prime power \(q\) and every integer \(L\ge1\),
\[
                             c(S_L(I_q))=q+1 .
\]
\end{proposition}
\begin{proof}
Call the original vertices \emph{branch vertices} and each replacement
path an \emph{arm}. A neighbor in \(I_q\) is called an original neighbor.

\step{Evasion}
At an unoccupied branch vertex \(z\), a cop lies within distance \(L\)
of at most one original neighbor of \(z\). Indeed two such neighbors have
a unique shortest path of length \(2L\) through \(z\), by the incidence
properties and uniform subdivision. Only its midpoint \(z\) can be within
\(L\) of both. Against \(q\) cops, choose an unoccupied branch vertex
and start at an original neighbor farther than \(L\) from every cop.

After the first cop turn the robber is still at an unoccupied branch
vertex \(z\). Choose an original neighbor \(w\) farther than \(L\) from
all cops and traverse the arm \(zw\) in \(L\) robber moves. Up to and
including the cop turn following the \(j\)-th move, the cops have had
at most \(j\) moves since this choice. A collision at that position would
put the colliding cop's initial position within \(j+(L-j)=L\) of \(w\).
Thus the robber reaches \(w\) and survives the next cop turn. Repeat.

\step{Capture}
Place a cop \(C_x\) at each point \(x\) of a fixed line \(M\).
If the robber starts at a point \(p\notin M\), send each \(C_x\) to
the line \(xp\) along its arm. These are all the lines through \(p\).
The cops reach them in \(L\) moves, before the robber's \(L\)-th move.
They now occupy every leaf of the subdivided star centered at \(p\).
Moving all of them inward together shrinks this star until capture.

Otherwise, barring capture, the robber is at a line \(\ell\) or inside
an arm incident with it. Pick \(x\in M\cap\ell\), arbitrarily if
\(\ell=M\). Advance only \(C_x\) toward \(\ell\). Until the robber first
visits a point, the robber stays in this star. On the arm \(x\ell\)
the robber must stay ahead of \(C_x\) toward \(\ell\), since passing
the cop would cause capture. There are two possible stopping events.

\smallskip\noindent
\emph{The robber reaches a point \(p\) first.}
This happens on a robber move. The other points of \(M\) are occupied
and the route to \(x\) is blocked, so \(p\notin M\). Finish moving
\(C_x\) to \(\ell=xp\) and send the other cops \(C_y\) to \(yp\).
All arrive in at most \(L\) further cop turns, as in the first case.

\smallskip\noindent
\emph{The cop reaches \(\ell\) first.}
The surviving robber is inside an arm \(\ell p\) with \(p\ne x\).
If \(p\in M\), both ends are occupied and one cop can sweep the arm.
Otherwise keep \(C_x\) at \(\ell\) and send each other \(C_y\) to \(yp\).
The robber moves first here, but needs at least \(L+1\) moves to reach
a different line, passing through \(p\). The cops arrive in \(L\) moves
and sweep the star as before.
\end{proof}

\subsection{Prescribing the spectrum exactly}
\begin{lemma}[Adding lengths along an edge]\label{lem:edge}
Let \(Y\) be connected with an edge \(uv\), and let \(A\) be a finite
set of integers at least four. For each \(a\in A\) add a new \(u,v\)-path
of length \(a-1\), with all interiors disjoint from one another and from
\(Y\). Keep \(uv\). The resulting graph \(X\) satisfies
\[
 \HH(X)=\HH(Y)\cup A,\qquad c(Y)\le c(X)\le\max\{2,c(Y)\}.
\]
Moreover, \(|V(X)|=|V(Y)|+\sum_{a\in A}(a-2)\).
The operation preserves 2-connectivity, and for even lengths it preserves bipartiteness.
\end{lemma}
\begin{proof}
A cycle using a new path uses it in full. The return path must be the
edge \(vu\) for the cycle to be induced, since otherwise \(uv\) is a chord.
Deleting one vertex from a 2-connected \(Y\) with the paths added leaves
the surviving parts attached to the connected remainder. Each added path has
\(a-2\) internal vertices and, for even \(a\), joins opposite parts in odd length.

As in the retract argument~\cite{BI}, project each new interior to \(u\),
fixing \(Y\). Legal moves have legal
images, giving the lower bound by evasion in \(Y\). For the upper bound,
play a winning strategy in \(Y\) against the projected robber. If projected
capture leaves the robber in a new interior, a cop is at \(u\). Keep that
cop there. A move to \(v\) loses on the next cop turn, so a second cop
can reach \(v\) and sweep the path toward \(u\).
\end{proof}

\begin{theorem}\label{thm:sparse}
For every \(k\ge8\) and integer \(L\ge2\), let \(q\) be the largest prime
with \(q^2+q+2\le k\). There is a 2-connected graph \(X_{k,L}\) with
\[
 \HH(X_{k,L})=\{4,5,6\}\cup\{2jL:3\le j\le k-1\},\qquad
 c(X_{k,L})=q+1 .
\]
There are exactly \(k\) lengths, and \(q+1=(1+o(1))\sqrt{k}\).
\end{theorem}
\begin{proof}
The core \(Y=S_L(I_q)\) has \(c(Y)=q+1\) by
Proposition~\ref{prop:plane}. Each cycle of \(I_q\) has even length
between \(6\) and \(2n_q\), with \(n_q\le k-1\). Hence \eqref{eq:subdivide}
puts every hole of \(Y\) in the desired set. Supply any missing lengths
by Lemma~\ref{lem:edge}. The incidence graph is 2-connected. After deleting
one line any two remaining lines still meet and each point retains an
incident line. The dual argument handles deletion of a point. Subdivision
preserves 2-connectivity since each original edge lies on a cycle.

There are \(k-3\) distinct long lengths, all greater than six. The prime
\(2\) is available for \(k\ge8\). The largest prime at most
\((\sqrt{4k-7}-1)/2\) is asymptotic to this quantity by the prime number
theorem~\cite{Apostol}. This gives the stated asymptotic.
\end{proof}

In fact the core already supplies every length \(2jL\) for
\(3\le j\le n_q\). By Lazebnik, Mellinger and Vega~\cite[Theorem~2]{LMV},
there are \(j\) distinct points in cyclic order with all \(j\) successive
joining lines distinct. Interleaving these points and lines gives a
simple \(2j\)-cycle of \(I_q\). Thus only \(o(k)\) lengths need to be
added, and for \(k=q^2+q+2\) they are just \(4,5,6\).

\step{Example}
With \(k=8\) and \(L=5\), the core comes from the Fano plane
(\(q=2\)). The exact spectrum is \(\{4,5,6,30,40,50,60,70\}\)
and the graph has cop number \(3\). Changing \(L\) moves the five long
lengths while keeping both the number of lengths and the cop number fixed.

\subsection{One sparse set and its initial segments}
Take \(L_k=2^{k^4}\) and put
\[
             S=\{4,5,6\}\ \cup\
                 \bigcup_{k\ge8}\{2jL_k:3\le j\le k-1\}.
\]
The gaps in block \(k\) are \(2L_k\), and the gap to the next block is
\(6L_{k+1}-2(k-1)L_k\). Both tend to infinity. For \(X\ge2\) only
\(k\le(\log_2 X)^{1/4}\) can contribute to \(S\cap[1,X]\). Summing
the block sizes gives
\[
                      |S\cap[1,X]|\le 3+\tfrac12\sqrt{\log_2 X}.
\]
Theorem~\ref{thm:sparse} therefore realizes every \(k\ge8\) inside this
one sparse set. The spectra chosen for different \(k\) need not be nested.

\step{Separating even the smallest lengths}
For \(k\ge6\) choose the largest prime \(q\) with \(q^2+q\le k\) and
any odd \(L\ge3\). Apply the same construction with target
\[
                    \{3L\}\cup\{2jL:3\le j\le k+1\}.
\]
It has exactly \(k\) lengths, one odd length and minimum gap \(2L\).
The cop number is \(q+1\sim\sqrt{k}\). When \(k=q^2+q\) it is exactly
\((1+\sqrt{4k+1})/2\). Taking, for example, \(L=2^{k^4}+1\) again
gives a common allowed set with diverging gaps.

\begin{proposition}\label{prop:prefix}
There is a single set \(T\) beginning with \(4,5,6\) whose gaps tend to
infinity such that for every sufficiently large \(k\) its first \(k\)
terms form the exact spectrum of a 2-connected graph with
\[
                     c(G)\ge\bigl(\sqrt{2/3}-o(1)\bigr)\sqrt{k}.
\]
Along a subsequence these graphs can have \(c(G)\sim\sqrt{k}\).
\end{proposition}
\begin{proof}
Set \(b_i=2^{2^i}\), \(B_i=\{2^{i+1}j:3\le j\le b_i+2\}\) for \(i\ge1\),
and \(T=\{4,5,6\}\cup\bigcup_{i\ge1}B_i\). For \(i\ge2\), every member
of \(B_i\) up to \(\max B_{i-1}\) already belongs to \(B_{i-1}\), by
doubling its index \(j\). All new terms exceed this maximum, and their
gaps, including the first gap from that maximum, are at least \(2^i\).
Hence the gaps diverge.

Suppose a prefix ends after \(u\) new terms of \(B_i\). Put
\(b=b_{i-1}\). Since \(\sum_{j<i-1} b_j=o(b)\), its size is
\(k=b+u+o(b)\). It contains all \(b\) terms of \(B_{i-1}\), and also
the first \(u+b/2-1\) terms of \(B_i\), counting the overlap.
The larger of these two block sizes is
\[
              s=\max\{b,u+b/2-1\}\ge 2(b+u)/3-1 .
\]
Use the scale of that block and the largest prime \(q\) with
\(q^2+q-1\le s\). The core \(S_L(I_q)\) then uses only lengths in the
block, and Lemma~\ref{lem:edge} supplies the rest of the prefix. This gives
\(c(G)=q+1\sim\sqrt{s}\). At the end of block \(i\), \(s=b_i\sim k\).
\end{proof}

\subsection{What would a sharp upper bound imply?}
The exact cop number in Theorem~\ref{thm:sparse} concerns a particular construction.
A bound for all graphs with that spectrum would have a wider consequence.
The same reduction works when every allowed length is even and large.

\begin{proposition}\label{prop:transfer}
Let \(H\) be a connected graph on \(n\ge3\) vertices and let \(s\ge2\) be an integer.
If a finite set \(A\) of integers at least four contains
\(\{3s,4s,\ldots,ns\}\), there is a graph \(X\) with
\[
      \HH(X)=A,\qquad c(H)\le c(X)\le c(H)+1 .
\]
If \(s\) and all members of \(A\) are even, \(X\) can be chosen bipartite.
\end{proposition}
\begin{proof}
Joret, Kami\'nski and Theis~\cite[Corollary~10 and Proposition~11]{JKT}
give \(c(H)\le c(S_s(H))\le c(H)+1\). By \eqref{eq:subdivide},
\(\HH(S_s(H))\subseteq A\). Apply Lemma~\ref{lem:edge} to supply the missing
lengths, using \(c(H)+1\ge2\). For even \(s\) the original vertices can all
lie in one part, and even added lengths preserve the bipartition.
\end{proof}
For Theorem~\ref{thm:sparse} take \(n=k-1\), \(s=2L\) and its displayed spectrum.
Alternatively, take \(n=k+2\) and \(A=\{3s,4s,\ldots,(k+2)s\}\).
Each choice gives exactly \(k\) lengths. In either case a uniform \(O(\sqrt{k})\)
bound for all graphs with these spectra would imply Meyniel's \(O(\sqrt n)\)
conjecture~\cite{BB,Frankl}. This holds even with \(L=2^{k^4}\) in the first choice or
\(s=2^{k^4}\) in the second. In the latter case the blocks have diverging
internal and intervening gaps, and it suffices to bound bipartite graphs.

\section{Consecutive forbidden hole lengths}\label{sec:gap}
Clow~\cite[Theorem~1.3]{Clow} considers the omission of two
successive lengths below a cutoff for long holes. We allow a whole interval
to be missing. Here \(K\) is the long-hole cutoff, \(s+2\) is
the start of the missing interval, and \(t\) counts its lengths.

\begin{theorem}\label{thm:gap}
Let \(K\ge4,\ s\ge2,\ t\ge1\) be integers. Suppose \(G\) has no hole of
length at least \(K\) and none of lengths \(s+2,s+3,\ldots,s+t+1\).
Put
\[
  q=s-1,\qquad L=q+\lfloor t/2\rfloor,\qquad K-2=mL+r,\quad 0\le r<L .
\]
Then
\[
 \boxed{\displaystyle c(G)\le mq+\min\{q,r\}
       \le (s-1)\left\lceil\frac{K-2}{s-1+\lfloor t/2\rfloor}\right\rceil .}
\]
\end{theorem}
At \(t=2\) the ceiling bound is \((s-1)\lceil(K-2)/s\rceil\), as in
Clow's Theorem~1.3~\cite{Clow}. Each additional pair of forbidden lengths lets the same
\(q\) cops guard one more vertex. We also have \(c(G)\le K-3-t\)
from Theorem~\ref{thm:upper} when \(s+t+1<K\).
This can improve the estimate for short intervals, in particular \(t=1\).

\subsection{A moving guard on a short path}
In the proof write \(a=s+1,\ b=s+t+1\). The forbidden interval is
\([a+1,b]=[q+3,b]\), where \(q=a-2\) and
\(L=\lfloor(b+q-2)/2\rfloor\). For integers \(i\le j\), let \([i,j]\)
denote the integer interval. The classical
one-cop guard of Aigner and Fromme~\cite{AF} protects an isometric
path. See also Gonz\'alez Hermosillo de la Maza and Mohar~\cite{GM}
on guarding isometric subgraphs. We combine Sivaraman's induced-path
pursuit~\cite{SivPath,Siv} with Clow's guards for the \emph{closed
neighborhood} of a short induced path~\cite[Lemmas~2.3 and~3.1]{Clow}.

To guard a vertex set means that each entry into it results in capture
by the next cop turn. We always take an immediate capture when available.
Let \(P=v_0\cdots v_{\ell-1}\) be an induced path of order \(\ell\) and
put \(O_P=G-N[P]\). A \emph{boundary vertex} \(u\) of \(P\) lies outside
\(P\) and has a neighbor on it. Write
\[
 A_u=\{i:uv_i\in E(G)\},\qquad \alpha_u=\min A_u,\qquad \beta_u=\max A_u .
\]
A group of \(q\) cops with start \(j\) occupies the vertices indexed by
\([j,j+q-1]\).

\begin{lemma}\label{lem:interval}
When \(q\le \ell\le L+1\), the starts of groups on \(P\) dominating a
boundary vertex \(u\) are precisely the nonempty integer interval
\[
                J_u=[l_u,r_u]=[\alpha_u-q+1,\beta_u]\cap[0,\ell-q].
\]
\end{lemma}
\begin{proof}
Consecutive indices \(i<j\) in \(A_u\) differ by at most \(q\).
Otherwise \(u\) and the segment from \(v_i\) to \(v_j\) induce a hole
of length \(j-i+2\) between \(a+1\) and \(\ell+1\le L+2\le b\).
The intervals \([i-q+1,i]\) for \(i\in A_u\) therefore overlap or are
consecutive as integer intervals. Intersect their union with the valid
starts. Here \(q\le L\le b-3\) follows from \(b\ge q+3\).
\end{proof}

\begin{lemma}\label{lem:lip}
For \(q\le \ell\le L\) there exists \(f_P:V(O_P)\to[0,\ell-q]\) with
\(|f_P(x)-f_P(y)|\le1\) for adjacent \(x,y\). At start \(f_P(x)\)
the group dominates every boundary vertex adjacent to \(x\).
\end{lemma}
\begin{proof}
Suppose \(x,y\) lie in the same component of \(O_P\) at distance
\(d=\dist_{O_P}(x,y)\), with boundary neighbors \(u,w\), respectively.
We claim \(l_w-r_u\le d\). If this fails, then \(l_w>0,\ r_u<\ell-q\),
and Lemma~\ref{lem:interval} gives
\(\delta=\alpha_w-\beta_u\ge q+d\).
A shortest \(u,w\)-path in \(G[V(O_P)\cup\{u,w\}]\) has length
\(d_0\le d+2\). It closes with the edges to \(v_{\beta_u}\) and
\(v_{\alpha_w}\) and the intervening segment of \(P\). The cycle is
induced by shortestness, the extremal indices and the absence of edges
from \(O_P\) to \(P\). Its length satisfies
\[
         a+1\le\delta+d_0+2\le 2\delta-q+4\le 2\ell-q+2\le b ,
\]
a contradiction. This proves the claim, also for \(x=y\).

We now use the distance formula for Lipschitz extension
of McShane~\cite{McS}, adapted to interval constraints. For \(x\in V(O_P)\),
take the maximum of \(0\) and all values
\[
                   l_w-\dist_{O_P}(x,y)
\]
where \(y\) lies in the component of \(x\) and \(w\) is a boundary
neighbor of \(y\). This defines \(f_P(x)\). Each term changes by at most
one along an edge, so the same holds for the maximum. For any boundary
neighbor \(u\) of \(x\), the choice \(y=x,w=u\) gives \(f_P(x)\ge l_u\)
and the claim gives \(f_P(x)\le r_u\). All values lie in \([0,\ell-q]\).
\end{proof}

A robber outside \(N[P]\) can enter it only at a boundary vertex.
Once a group is at \(f_P(x)\) on the cop turn observing \(x\), it can
therefore guard \(N[P]\) by tracking \(f_P\) on subsequent turns.

\subsection{Extending the guard to the new endpoint}
The last group must be able to approach a new vertex while still guarding
the old path. The robber might already be adjacent to that new vertex.
The following extension of Lemma~\ref{lem:lip} handles this case.

\begin{lemma}\label{lem:endpoint}
Let \(P'=v_0\cdots v_{\ell-1}\) be induced, \(q<\ell\le L\).
Set \(z=v_{\ell-1}\), \(Q=P'-z\) and \(D=G-N[Q]\).
Define the start on \(P'\) at \(x\in V(D)\) by
\[
 g(x)=\begin{cases}
 \ell-q,& x\sim z,\\
 f_{P'}(x),& x\not\sim z ,
 \end{cases}
\]
where \(\sim\) denotes adjacency. Then \(g\) changes by at most one along
any edge of \(D\). After a group takes start \(g(x)\), every robber move
from \(x\) into \(N[P']\), including a stay there, loses by the next cop turn.
\end{lemma}
\begin{proof}
Since \(Q\ne\varnothing\), we have \(z\notin D\). If adjacent \(x,x'\in D\)
satisfy \(x\sim z\) and \(x'\not\sim z\), then \(x\) is a boundary vertex of
\(P'\) with unique path neighbor \(z\). Lemma~\ref{lem:lip} forces the group
at \(f_{P'}(x')\) to cover \(x\), hence to occupy \(z\). Thus the two
starts agree. On all other edges the assertion is immediate.

For \(x\not\sim z\) the guarding assertion follows from Lemma~\ref{lem:lip}.
If \(x\sim z\), the group occupies the last \(q\) vertices, including \(z\).
An uncovered reply \(y\in N[P']\) must therefore be adjacent to \(x\),
lie off \(P'\), miss \(z\), and have a neighbor in \(Q\). Let \(i\) be
its last neighbor index. Then \(\delta=\ell-1-i\ge q\). The segment
\(v_i\cdots z\) closes through \(x,y\) to form an induced cycle, since
\(x\) misses \(Q\) and \(y\) misses every later path vertex. Its length
lies between \(q+3\) and \(\ell+2\le b\), a contradiction.
\end{proof}

\subsection{Growing the path and confining the robber}
\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Put \(h=K-1\) and \(W=h-1=K-2\).
Use \(m\) groups of \(q\) cops on consecutive pieces of capacity \(L\)
and, if \(r>0\), one group of \(\min(q,r)\) cops on a final piece of
capacity \(r\). Total capacity is \(W\). The cops maintain these pieces
in order on the last \(W\) vertices of a growing induced path, or the
entire path if it is shorter. Fill the pieces from left to right.

\step{The regions}
Start together at \(v_0\). A surviving robber starts outside \(N[v_0]\)
in a component \(C_1\) of \(G-N[v_0]\). Set \(C_0=V(G)\) and identify
components with their vertex sets. Given the path \(v_0\cdots v_p\),
\(C_{i+1}\) is a component of \(G[C_i\setminus N[v_i]]\) for \(0\le i\le p\).
For \(1\le i\le p\), \(v_i\) is outside \(C_i\) with a neighbor in \(C_i\).
The set \(C_i\) is anticomplete to \(v_0,\ldots,v_{i-1}\). At the start
of an extension the surviving robber lies in \(C_{p+1}\).

\step{Why one endpoint can be released}
Every \(y\notin C_{p+1}\) adjacent to some \(x\in C_{p+1}\) belongs to
the closed neighborhood of the last \(\min\{p+1,h-2\}\) path vertices.
Indeed \(y\) cannot itself be a path vertex. If it had no path neighbor,
the edge \(xy\) would keep it in the same component as \(x\) at every
deletion. Let \(i\) be its largest adjacent path index. If \(y\) misses
the indicated suffix, then \(p-i\ge h-2\) and \(y\notin C_p\).
A shortest \(v_p,y\)-path with interior in \(C_p\) exists since \(v_p\)
has a neighbor there and \(x\in C_p\). It has length at least two.
Together with \(yv_i\) and \(v_i\cdots v_p\) this gives a hole of length
at least \(p-i+3\ge K\). Shortestness, the choice of \(i\) and the
anticompleteness of \(C_p\) to the earlier vertices exclude all chords.
This contradiction proves the assertion. When \(W\) vertices are guarded,
the oldest may thus be released before the new vertex is secured.

\step{Choosing the extension}
Choose \(z=v_{p+1}\in C_p\cap N(v_p)\) with a neighbor in \(C_{p+1}\).
Follow a path inside \(C_p\) from a neighbor of \(v_p\) to \(C_{p+1}\)
and take the vertex just before first entry. For \(p=0\) start at \(v_0\).
The new path is induced. We keep the robber confined to the \emph{old}
region \(C_{p+1}\) throughout the following moves.

\step{Changing the pieces}
Before the suffix is full, extend its last piece, or send an unused group
to \(z\) to open a new piece while the other groups keep guarding.
Once full, slide the pieces one vertex to the right, one group at a time
from left to right. The first group's old left endpoint can be released.
Every later group's old left endpoint already belongs to the preceding
group's new piece. Each new right endpoint except \(z\) is still guarded
by the next group. A moving group must therefore protect the closed
neighborhood of the intersection of its old and new pieces. On reaching
its final position it must guard the new piece as well.

For a piece of order at most \(q\) occupy every vertex, stacking any
surplus at the right endpoint. To extend it within this range move the
surplus to \(z\). To shift such a full piece move all its cops one step
right. This includes a final piece of capacity one. The common vertices
remain occupied. If the new piece ends at \(z\), the cop there prevents
any surviving reply in \(N[z]\). At order \(q\) a group of \(q\) cops
has the unique possible start.

\step{Transferring a group on a longer piece}
Let \(P,P'\) be the old and new pieces with \(|P'|>q\). Use absolute
indices on the full path for group starts. The old target is \(f=f_P\).
The new target is \(g=f_{P'}\) unless \(P'\) ends at \(z\), in which
case use Lemma~\ref{lem:endpoint}. Both functions are defined on
\(C_{p+1}\) and change by at most one per robber move. All other active
groups track their assigned targets on every turn.

At each cop turn observing the robber at \(x\), move the group one step
toward \(g(x)\), or stay at equality. Its resulting start lies in
\[
                 [\min\{f(x),g(x)\},\max\{f(x),g(x)\}].
\]
Indeed the group had tracked the old target at the preceding observation,
so on the first turn it starts within one of \(f(x)\). On later turns
the two ends of the interval have changed by at most one. A step toward
\(g(x)\) brings the group inside in either case.

Both targets dominate any possible reply \(y\) in \(N[P\cap P']\).
If \(y\) lies off the union path, Lemma~\ref{lem:interval} applied to
\(P\cup P'\), of order at most \(L+1\), shows that every intermediate
start dominates \(y\) as well. For \(y\) on the union path this follows
directly, since the starts covering a path vertex form an interval.
Thus every possible exit from \(C_{p+1}\) is guarded throughout.
Until the group meets its new target the step direction cannot reverse,
since the target moves by at most one. Strict motion on a finite path
ends, so each transfer finishes.

\step{Shrinking the region}
Once the final group reaches its target, any surviving reply is outside
\(N[z]\), by Lemma~\ref{lem:endpoint} or by direct occupation. This is
also true when a new piece has just opened. The reply remains in
\(C_{p+1}\). Take \(C_{p+2}\) to be its component in
\(G[C_{p+1}\setminus N[z]]\). On the next cop turn, let every active
group track its ordinary target
or keep its short piece occupied. The final group can do so because
Lemma~\ref{lem:endpoint} holds across the last reply and its extended
target agrees with the ordinary one outside \(N[P']\).
The new region is strictly smaller because \(z\) has a neighbor in
\(C_{p+1}\). Finiteness forces capture. The group sizes sum to
\(mq+\min\{q,r\}\).
\end{proof}

\subsection{Two useful forms of the bound}
When the omitted lengths start at four and end at \(b\), take
\(s=2,\ t=b-3\). Theorem~\ref{thm:gap} gives
\[
    c(G)\le\left\lceil\frac{K-2}{\lfloor(b-1)/2\rfloor}\right\rceil .
\]
For \(b\ge13\), compare this with Clow's bound
\(\lceil(K-2)/\lfloor b/4\rfloor\rceil+1\) for the same initial interval~\cite[Theorem~1.2]{Clow}.
Clow's Conjecture~4.1~\cite{Clow} asks for \(2K/b+O(1)\) uniformly.
Since \(\lfloor(b-1)/2\rfloor\ge(b-2)/2\), our bound is at most
\(2K/b+1+4K/(b(b-2))\). This gives the requested form for \(b\ge\sqrt K\)
and leaves the uniform question open in the remaining range.

For example, forbidding \(4,5,6,7\) and all lengths at least \(K\) gives
\(\lceil(K-2)/3\rceil\). Forbidding \(6,7,8,9\) instead gives
\(3\lceil(K-2)/5\rceil\). The location of the interval matters.

More generally let \(3\le a<b<h\) and
\(\HH(G)\subseteq[4,a]\cup[b+1,h]\), interpreting an empty interval
as the empty set. Put \(q=a-2,\ L=\lfloor(b+q-2)/2\rfloor\) and
\(R=\lceil(h-2)/L\rceil\). Theorem~\ref{thm:gap} with
\(s=a-1,\ t=b-a,\ K=h+1\) gives
\[
              c(G)\le qR+1 .
\]
Indeed \(R\) full groups cover at least \(h-2\) places, and one extra
place costs at most one cop. For \(a\ge4\), \(L\ge b/3\), giving
\(c(G)\le(a-2)(3h/b+1)+1\). In particular \(ah/b=o(k)\) forces
\(c(G)=o(k)\) for spectra of size \(k\).

\subsection{Combining different forbidden intervals}
The groups can use different parts of the list of forbidden lengths.
The only interaction between successive groups is that one covers an
endpoint while the other changes position.

\begin{corollary}\label{cor:multiple}
Suppose all holes have length below \(K\). Let \(L_1+\cdots+L_p=K-2\)
with \(1\le q_i\le L_i\) integers. For each \(i\) with \(q_i<L_i\),
assume that \(G\) has no hole of any length in
\[
                    [q_i+3,\,2L_i-q_i+2] .
\]
Then \(c(G)\le\sum_{i=1}^{p}q_i\).
\end{corollary}
\begin{proof}
Assign \(q_i\) cops to a piece of capacity \(L_i\). A piece with
\(q_i=L_i\) is occupied in full. For any other piece apply
Lemmas~\ref{lem:interval}--\ref{lem:endpoint} with \(q=q_i\) and a block
of \(2(L_i-q_i)\) missing lengths. This gives capacity \(L_i\).
The proof of Theorem~\ref{thm:gap} uses only the total capacity to release
the oldest vertex. The transfer of a group uses its own interval condition
and the preceding and following groups' coverage of the shared endpoints.
The same schedule therefore works.
\end{proof}
One can optimize over all these partitions. Let \(w(L)\) be the least
\(1\le q\le L\) for which the interval in the corollary contains no
permitted length, allowing \(q=L\) for an empty interval. Set \(D(0)=0\)
and
\[
                 D(u)=\min_{1\le L\le u}\{D(u-L)+w(L)\}.
\]
Splitting off the final piece shows that \(c(G)\le D(K-2)\).

\step{How far a consecutive group can guard}
There is a local obstruction to increasing \(L=q+\lfloor t/2\rfloor\)
by one. Assume \(K>q+t+3\) and consider the permitted cycle \(C_{q+t+3}\).
Take \(L+1\) consecutive vertices as the path \(P\). The complementary
arc between its endpoints has length \(\lceil t/2\rceil+3\).
Along this arc consider the two positions at distance two from the
respective endpoints. Both are outside \(N[P]\). At either position
the robber can threaten the neighboring entry into \(N[P]\).
For \(q\) consecutive cops confined to \(P\), guarding that entry forces
the group to occupy the corresponding endpoint.

The robber can travel between the two positions outside \(N[P]\) in
\(\lceil t/2\rceil-1\) moves, while the extreme starts differ by
\(\lfloor t/2\rfloor+1\). If the positions coincide, both threats are
simultaneous. Thus a single consecutive group on \(P\) cannot always
guard a piece of order \(L+1\). This obstruction concerns this guarding
rule alone. It leaves open the best bound for the game.

\subsection{A bounded example with many permitted lengths}
For \(k\ge4\), put
\[
              U_k=\{4,5,6\}\cup
                 \{k^4+jk^2:0\le j\le k-4\}.
\]
It has \(k\) lengths. In Theorem~\ref{thm:gap} take \(s=5\), \(t=b-a\), \(K=h+1\) and
\(a=6,\ b=k^4-1,\ h=k^4+(k-4)k^2\). The first interval contains exactly
\(4,5,6\), and every large permitted length lies between \(b+1=k^4\)
and \(h\). The intervening integers in this second interval need not
occur. We have \(q=4,\ L=\lfloor(k^4+1)/2\rfloor\ge k^4/2\) and
\(h-1\le3k^4/2\). Thus \(\lceil(h-1)/L\rceil\le3\) and
\[
                 \HH(G)\subseteq U_k\quad\Longrightarrow\quad c(G)\le12 .
\]

The sets \(U_k\) all lie in one set with diverging gaps. Within each
long block the step is \(k^2\), and the next block starts
\((k+1)^4-k^4-(k-4)k^2\) beyond its last term. Exact realization of
\(U_k\) follows by starting from a single edge and applying
Lemma~\ref{lem:edge}. The upper bound of \(12\) applies to \emph{every}
graph with spectrum contained in \(U_k\).

\subsection{Nested spectra with a slowly growing upper bound}
The same argument permits a stronger separation along a sequence of
prefixes. Let \(\varphi:\NN\to\NN\) be any nondecreasing unbounded
function. There is an infinite set \(V\) starting with \(4,5,6\) and
having gaps tending to infinity, with initial segments \(V_n\) of sizes
\(K_n\to\infty\) such that for every \(n\ge1\)
\[
          \HH(G)\subseteq V_n\quad\Longrightarrow\quad
          c(G)\le\min\{3\sqrt{K_n}-6,\varphi(K_n)\}.
\]
\begin{proof}
Start with \(V_0=\{4,5,6\}\). Given \(V_{n-1}\), write \(a=\max V_{n-1}\).
Choose an integer \(m\ge a^2\) with \(\varphi(m)\ge3a-6\), and append
\[
              V_n=V_{n-1}\cup\{am^2+ja:0\le j<m\}.
\]
The step \(a\) and the preceding gap \(am^2-a\) tend to infinity.
Thus \(V=\bigcup_n V_n\) has the required gaps. Take
\(b=am^2-1\) and \(h=am^2+(m-1)a\) in Theorem~\ref{thm:gap}, taking \(s=a-1,\ t=b-a,\ K=h+1\).
Since \(a\ge6\), we have \(L=\lfloor(am^2+a-5)/2\rfloor\ge am^2/2\)
and \(h-1\le3am^2/2\), so \(\lceil(h-1)/L\rceil\le3\). The bound is \(3(a-2)=3a-6\).
Now \(K_n\ge m\ge a^2\) and \(\varphi(K_n)\ge\varphi(m)\), as needed.
\end{proof}

\step{Why a long-hole cutoff is needed}
Joret, Kami\'nski and Theis~\cite[Lemma~8]{JKT} already show that cop
number is unbounded at any fixed lower bound on girth. Here this can
be seen explicitly.
If its largest length is \(b\), fix \(L\ge2\) with \(6L>b\). Every hole of
\(S_L(I_q)\) has length at least \(6L\), but its cop number is \(q+1\)
by Proposition~\ref{prop:plane}. This tends to infinity with \(q\).

\section{Bipartite hole spectra}\label{sec:bip}
Excluding every odd hole leaves gaps of size two between successive permitted
lengths. This allows much larger cop numbers than the lower bounds in
Section~\ref{sec:sparse}. The difference already appears in the incidence graphs
used there, before any subdivision.

For comparison, Joret, Kami\'nski and Theis~\cite[Proposition~4]{JKT}
give \(\ell\) cops for \(P_{2\ell}\)-free bipartite graphs. Our restriction
concerns the number of hole lengths, which allows arbitrarily long induced
paths. The direction of the parity restriction matters as well. Javadi
and Momeni~\cite{JM} give a two-cop bound when claws and \emph{even}
holes are both excluded.

\subsection{A linear lower bound with a prescribed spectrum}
\begin{theorem}\label{thm:main}
For every integer $k\ge 1$ there is a $2$-connected bipartite graph $G$ such that
\[
   \HH(G)=\{4,6,\ldots,2k+2\}
   \qquad\text{and}\qquad c(G)=\lfloor k/2\rfloor+2 .
\]
\end{theorem}
\noindent
The case $k=1$ follows from $C_4$. For the rest of the proof fix $k\ge2$ and put
$r=\lfloor k/2\rfloor$. We first build a graph with the required cop number and no hole
longer than $4r+2$. Then we supply any missing lengths.

\subsection*{The robber's strategy}
For a vertex $x$ in one part of a bipartite graph and a set $A$ of other vertices in that
part, call $y$ a \emph{private neighbor} of $x$ against $A$ if $y$ is adjacent to $x$
and to no member of $A$. Suppose that
\begin{equation}\label{eq:escape}
   |N(x)\setminus N(A)|\ge r+2
   \quad\text{for every such pair }(x,A)\text{ with }|A|\le r ,
\end{equation}
where $N(A)=\bigcup_{a\in A}N(a)$. This condition applies in both parts.
In the terminology of Stinson and Wei~\cite{SW}, the neighborhoods
on each side form a \((1,r;r+2)\)-cover-free family. The extra private
neighbors protect against cops on the opposite side. Compare the
one-vertex avoidance condition in Pra{\l}at~\cite[Section~3]{Pr}.

Against $r+1$ cops, choose a part with at most $r$ cops and an unoccupied vertex $x$
there. Such a vertex exists since both parts have size at least $r+2$. The robber starts
at an unoccupied private neighbor of $x$ against those cops. This vertex is outside all
closed cop neighborhoods, so the robber survives the first cop move.

After any cop move the robber is at an unoccupied vertex $x$. If all cops lie in the
part containing $x$, the robber stays, since that part is independent. Otherwise at most
$r$ cops lie there. By \eqref{eq:escape} the robber can move to an unoccupied private
neighbor against those cops. Cops in the destination part cannot be adjacent to that
neighbor. This restores safety and proves $c\ge r+2$.

\subsection*{A dense random graph}
Take parts $L,R$ of size $n$ each and omit each cross edge independently with probability
\[
    p=\left(\frac{(\log n)^2}{n}\right)^{1/r}.
\]
Let $Y_0$ be the resulting graph and $D_0$ the bipartite graph of omitted edges. All
limits in this proof are for fixed $r$ as $n\to\infty$. For fixed $x,A$ with $|A|\le r$, the
number of private neighbors is binomial with mean
$n(1-p)p^{|A|}\ge(1-p)(\log n)^2$.
By the binomial lower-tail bound, the probability of fewer than $2r+2$ private neighbors
is $\exp(-\Omega((\log n)^2))$. A union bound over $O_r(n^{r+1})$ choices gives at least
$2r+2$ private neighbors simultaneously with probability tending to one.

\subsection*{Fixing the cop number}
With probability tending to one a fixed $(r+1)$-set $S\subset L$ dominates $R$, since
the expected number of missed vertices is $np^{r+1}=p(\log n)^2=o(1)$. Moreover,
every two vertices in a common part have at least two common neighbors with probability
tending to one. Indeed, for each pair this count has distribution
$\operatorname{Bin}(n,(1-p)^2)$, and there are fewer than $n^2$ pairs. This property
ensures $2$-connectivity, since after any vertex deletion each part remains connected
through the other part and there is still a cross edge.

We may now add any matching of cross edges. Each member of $A$ gains at most one
neighbor, so at most $r$ private neighbors are lost per pair $(x,A)$. Thus
\eqref{eq:escape} holds after the addition. Conversely, station $r+1$ cops on $S$.
A robber visiting $R$ loses on the next cop turn. A robber remaining in $L$ cannot
move, so one more cop can walk to the robber. The cop number is exactly $r+2$.

\subsection*{A matching that excludes all long holes}
Put $t=2r+2$ and let $F$ be obtained by deleting the edges of a Hamilton cycle
from $K_{t,t}$. This is a connected $2r$-regular graph. Indeed, consecutive vertices
on the left in the cyclic order share $t-3\ge1$ neighbors in $F$, and every right
vertex has positive degree.

We use the overlap count for strictly balanced graphs
\cite[Section~3.2]{JLR}. With probability tending to one, distinct copies
of $F$ in $D_0$ are vertex-disjoint.
Here copies are ordinary subgraphs, identified by their edge sets. Suppose two distinct
copies overlap in $v>0$ vertices and $e$ edges. Then $e<rv$, since equality would
give full degree $2r$ at every shared vertex in the intersection, forcing both connected
copies to coincide. Write $h=2t=|V(F)|$, so $|E(F)|=rh$. For each possible overlap
type the expected number of such pairs is at most
\[
   O_r\big(n^{2h-v}p^{2rh-e}\big)
   =O_r\big(n^{e/r-v}(\log n)^{\,4h-2e/r}\big)=o(1).
\]
There are only finitely many types. Fix an outcome satisfying this and all the preceding
properties. Remove one edge from every copy of $F$ in $D_0$. The removed edges form
a matching. Adding them to $Y_0$ gives a graph $Y$ whose bipartite complement contains
no $F$, since deleting edges cannot create an ordinary subgraph.

Any hole of length at least $2t$ in $Y$ would give a copy of $F$ in its bipartite
complement. Indeed, $2t$ consecutive vertices induce either the full cycle or a path.
In the path case the complement contains $F$ after ignoring the edge between the path
ends. Hence every hole in $Y$ has length at most $2t-2=4r+2$.

\subsection*{Completing the spectrum}
Since \(4r+2\le 2k+2\), Lemma~\ref{lem:edge} supplies every missing even
length from \(4\) to \(2k+2\), preserving 2-connectivity, bipartiteness and
the cop number \(r+2\). This proves Theorem~\ref{thm:main}.\hfill\(\square\)

\begin{corollary}\label{cor:bip}
Let \(b(k)\) and \(f_{\rm odd}(k)\) denote the largest cop numbers among connected
bipartite graphs and connected odd-hole-free graphs, respectively, with
exactly \(k\) hole lengths. For \(k\ge1\),
\[
        \lfloor k/2\rfloor+2\le b(k)\le f_{\rm odd}(k)\le k+1 .
\]
\end{corollary}
\begin{proof}
Every bipartite graph is odd-hole-free. Apply Theorems~\ref{thm:main}
and~\ref{thm:upper}.
\end{proof}

\end{document}